\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Universal ideals and positive Borel complexity},pdfauthor={Zhenyu Sun}}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\newcommand{\I}{\mathcal{I}}
\newcommand{\J}{\mathcal{J}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\Hh}{\mathcal{H}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\Lcl}{\mathcal{L}}
\newcommand{\Fin}{\mathsf{Fin}}
\newcommand{\LO}{\mathsf{LO}}
\newcommand{\WO}{\mathsf{WO}}
\newcommand{\Code}{\mathsf{C}}
\newcommand{\Id}{\mathsf{Id}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\tr}{\leq_{\mathrm{tr}}}
\newcommand{\wrk}{\leq_{\mathrm{wRK}}}
\newcommand{\mle}{\leq_{\mathrm{mc}}}
\newcommand{\fsd}{F_{\sigma\delta}}
\newcommand{\pithree}{\boldsymbol{\Pi}^{0}_{3}}
\newcommand{\sigmathree}{\boldsymbol{\Sigma}^{0}_{3}}
\newcommand{\sone}{\boldsymbol{\Sigma}^{1}_{1}}
\newcommand{\pone}{\boldsymbol{\Pi}^{1}_{1}}
\newcommand{\PS}[1]{\boldsymbol{\Sigma}^{+}_{#1}}
\newcommand{\PP}[1]{\boldsymbol{\Pi}^{+}_{#1}}
\newcommand{\cat}{\mathbin{{}^\frown}}
\newcommand{\pref}{\sqsubseteq}
\newcommand{\spr}{\sqsubset}
\newcommand{\npos}{\mathrm{ht}_{\wedge}}
\newcommand{\pow}{\mathcal{P}}
\newcommand{\ddd}{\mathfrak{d}}
\newcommand{\Sn}[1]{\boldsymbol{\Sigma}^{1}_{#1}}
\newcommand{\hmnames}{Hru\v{s}\'ak and Meza-Alc\'antara}

\title{Universal ideals and positive Borel complexity}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A restriction-universal ideal contains every ideal in its class, up to isomorphism, as a restriction to a positive set. We answer two questions of \hmnames{} for ideals on countable sets. We assume that each ideal contains every finite set. No hereditary Borel family bounds the $\fsd$ ideals under continuous monotone reductions, even for tall $\pithree$-complete source ideals. The obstruction is the least depth of conjunctions in a positive formula for the complement of an ideal. This rank takes every nonzero countable value on $\pithree$-complete ideals.

We characterize families with a common $\fsd$ trace upper bound by analytic sets of ideal codes. The $\fsd$ ideals have a trace-cofinal $\omega_1$-chain of indivisible ideals. Within the class of tall $\fsd$ ideals, the existence of a trace-cofinal $\omega_1$-chain is independent of $\mathsf{ZFC}$, assuming its consistency.

The analytic ideals have a restriction-universal member, unique up to isomorphism and indivisible. The same holds for coanalytic ideals and for $\Sn{n}$ ideals at every $n\ge1$. If ideals may omit singletons, analytic universality persists and indivisibility fails for every universal analytic ideal.
\end{abstract}

\begingroup

\par
\endgroup

\tableofcontents

\section{Introduction}\label{sec:intro}

Which families of ideals on a countable set can be recovered as the restrictions of a single ideal in the family? \hmnames{} studied this problem for $F_\sigma$ ideals and analytic $P$-ideals. They asked whether the classes of $\fsd$ ideals and of analytic ideals admit universal ideals, and whether one can also require that in every bipartition one side carry a copy of the entire ideal~\cite[Theorem~2.1 and Question~2.2]{hm}.

For $\fsd$ ideals the obstruction already appears in the maps that realize restrictions. An injection of ground sets induces a continuous map on power sets that preserves inclusion. Ordinary Borel complexity cannot distinguish the $\pithree$-complete ideals under continuous reductions. Requiring the reductions to preserve inclusion exposes a rank that is unbounded in $\omega_1$ even among these ideals.

For analytic ideals, a universal analytic set gives a construction on the binary tree. Two distinct branches meet only finitely often. When every finite set belongs to the ideal, these intersections do not affect the prescribed traces. The singleton convention matters for the partition question, and we give the answers under both conventions.

\subsection{Definitions and main results}

Let $D$ and $E$ be countably infinite sets. We identify $\pow(D)$ with the Cantor space $2^D$. Except in Section~\ref{sec:conventions}, an \emph{ideal} on $D$ is a proper hereditary family $\I\subsetneq 2^D$ closed under finite unions and containing $\Fin(D)=[D]^{<\omega}$. Here heredity means closure under taking subsets. Write $\B^+=2^D\setminus\B$ for the complement of a family on $D$, and
\begin{equation*}
  \I\res A=\{X\subseteq A:X\in\I\}
\end{equation*}
for the restriction to $A\subseteq D$. It is proper exactly when $A$ is \emph{positive}, that is, $A\in\I^+$. An ideal is \emph{tall} if every infinite set contains an infinite member of the ideal. We use $\fsd$ and $\pithree$ interchangeably. Completeness for a pointclass refers to continuous reductions from Cantor space.

For ideals $\I$ on $D$ and $\J$ on $E$, a \emph{trace embedding} is an injection $e:D\to E$ such that
\begin{equation*}
  X\in\I\quad\Longleftrightarrow\quad e[X]\in\J
  \qquad (X\subseteq D)\,.
\end{equation*}
Write $\I\tr\J$ if such an embedding exists. Its range is positive, and $e$ gives an isomorphism of $\I$ with $\J\res e[D]$. An isomorphism of $\I$ with $\J$ is a bijective trace embedding. An ideal in a class is \emph{restriction-universal}, or simply \emph{universal}, if every member of the class embeds into it as a trace.

An ideal $\I$ is \emph{indivisible} if for every partition $D=A_0\sqcup A_1$ one has $\I\res A_i\cong\I$ for some $i$. Iterating gives the analogous assertion for finite partitions. A universal ideal with this property is \emph{Fra\"iss\'e-universal} in the sense of~\cite[p.~68]{hm}. The stronger condition of \emph{homogeneity} requires $\I\res A\cong\I$ for every positive $A$~\cite[Definition~1.3]{kt}.

Following Beros~\cite[Definition~1.1]{beros}, write $\I\wrk\J$ if some function $f:E_0\to D$ on an infinite $E_0\subseteq E$ satisfies $X\in\I$ exactly when $f^{-1}[X]\in\J$. This is \emph{weak Rudin--Keisler reducibility}. For arbitrary families, $\I\mle\J$ means that $\I=q^{-1}[\J]$ for a continuous map $q:2^D\to 2^E$ with $q(X)\subseteq q(Y)$ whenever $X\subseteq Y$. We call this a \emph{continuous monotone reduction}.

\begin{mainthm}\label{thm:A}
No hereditary Borel family in $2^\omega$ bounds all $\fsd$ ideals under $\mle$. This holds separately for the tall $\pithree$-complete ideals and for the non-tall $\pithree$-complete ideals. In particular, no Borel ideal bounds the $\fsd$ ideals under $\wrk$ or $\tr$.
\end{mainthm}

Although one ideal cannot suffice, one can arrange a cofinal family into a chain. Here cofinality is the least cardinality of a cofinal subfamily of the class in question.

\begin{mainthm}\label{thm:B}
There is a trace-cofinal sequence $(\U_\xi)_{\xi<\omega_1}$ of indivisible $\fsd$ ideals such that for $\eta<\xi$,
\begin{equation*}
  \U_\eta\tr\U_\xi\qquad\text{and}\qquad \U_\xi\not\mle\U_\eta\,.
\end{equation*}
The cofinality of the $\fsd$ ideals is $\aleph_1$ under each of $\tr$, $\wrk$ and $\mle$.
\end{mainthm}

For tall $\fsd$ ideals the last conclusion holds for $\wrk$ and $\mle$. Their trace cofinality is $\aleph_1$ under the continuum hypothesis and can consistently equal $2^{\aleph_0}>\aleph_1$ (Theorem~\ref{q:tall-trace}).

\begin{mainthm}\label{thm:C}
There is a restriction-universal analytic ideal. Every such ideal is indivisible, and any two are isomorphic. The same assertions hold for coanalytic ideals and, for each $n\ge1$, for $\Sn{n}$ ideals.
\end{mainthm}

In particular, the analytic ideal in Theorem~\ref{thm:C} is Fra\"iss\'e-universal. It cannot be homogeneous, since it has a positive trace isomorphic to $\Fin$ and also has infinite members. Under the broader axioms allowing missing singletons, Proposition~\ref{prop:weak-convention} gives a universal analytic ideal and shows why none can be indivisible.

\subsection{Proofs and related work}

Positive formulas use only finite inclusion tests, conjunctions and disjunctions. Building on the theory of monotone reducibility and positive separation~\cite{cenzer,dougherty,dougherty2,dyck,greg}, we measure the depth of conjunctions in a formula for $\I^+$. Section~\ref{sec:pos} shows that the least such depth $\rho(\I)$ cannot increase under passage to a trace. Rank one characterizes the Farah ideals~\cite{farah,kwela}.

Kwela obtained tall and non-tall $\fsd$ ideals that are not Farah by a category argument on branches~\cite[Lemma~3.5 and Theorem~3.6]{kwela}. In Sections~\ref{sec:tree} and~\ref{sec:exact} we assign ordinals below $\alpha$ to the levels of a tree. For each $0<\alpha<\omega_1$, every branch is positive for the resulting ideal $\I_\alpha$. A positive formula of depth at most $\alpha$ true on all branches must also hold on a member of the ideal. In the other direction, a recursive test for arbitrarily long extensions gives $\rho(\I_\alpha)=\alpha+1$. The complements of $\I_\alpha$ and of its countable power occupy adjacent levels of the positive Borel hierarchy inside $\sigmathree$. Products supply limit ranks, and the constructions of Section~\ref{sec:spectrum} preserve rank while imposing tallness or indivisibility.

Section~\ref{sec:codes} gives a criterion for a common $\fsd$ trace upper bound. The criterion asks for an analytic set consisting of valid codes and representing every member of the family. To prove sufficiency we place the coded ideals along branches and use a finite chain cover to reduce the tests on all branches to countably many tests on cones. Section~\ref{sec:cofinal} applies the criterion to cofinality and to the variation of rank in continuous families. Section~\ref{sec:projective} adapts Beros's projective constructions~\cite{beros} to trace embeddings. We discuss the singleton convention in Section~\ref{sec:conventions} and end with a question about bounded rank in Section~\ref{sec:outlook}.

\section{Positive formulas and monotone reductions}\label{sec:pos}

\subsection{Trace embeddings}

The three reductions satisfy
\begin{equation}\label{eq:orders}
  \I \tr \J \quad\Longrightarrow\quad \I \wrk \J \quad\Longrightarrow\quad \I \mle \J\,.
\end{equation}
The inverse of a trace embedding on its range witnesses the first implication. For the second, the map $X\mapsto f^{-1}[X]$ copies one input coordinate at each point of the domain of~$f$ and is zero elsewhere.

Mutual weak Rudin--Keisler reducibility allows nonisomorphic ideals. For example, let $\J$ consist of the subsets of $\{0,1\}\times\omega$ that meet row~$0$ in a finite set. That row gives a trace embedding of $\Fin$ into~$\J$, and the map $j\mapsto(0,j)$ witnesses $\J\wrk\Fin$. Yet $\J$ has an infinite member. For trace embeddings, the Cantor--Bernstein argument gives an isomorphism. The corresponding result for restrictions of a single ideal appears in~\cite[Theorem~2.1]{kt}.

\begin{lemma}[Cantor--Bernstein for traces]\label{lem:cb}
If $\I\tr\J$ and $\J\tr\I$, then $\I$ and $\J$ are isomorphic.
\end{lemma}

\begin{proof}
Let $e:D\to E$ and $g:E\to D$ witness the two embeddings. Put
\begin{equation*}
  A=\bigcup_{n<\omega}(g\circ e)^n[D\setminus g[E]]\,.
\end{equation*}
Since $g[E\setminus e[A]]=D\setminus A$, the maps $e$ on $A$ and $g^{-1}$ on $D\setminus A$ together define a bijection $\pi:D\to E$. For each $X\subseteq D$, the two parts $X\cap A$ and $X\setminus A$ belong to $\I$ exactly when their respective images under $\pi$ belong to $\J$. In each ideal, membership of a set is equivalent to membership of both parts.
\end{proof}

In particular, to prove indivisibility it suffices to embed the ideal as a trace inside one color class. The inclusion of that class supplies the reverse embedding.

\subsection{Conjunction depth}

For a finite $F\subseteq D$, write $[F]^+=\{X\subseteq D:F\subseteq X\}$. These clopen sets generate every upward closed open set by countable unions. Indeed, if $X$ belongs to such a set $U$, choose a basic neighborhood of $X$ contained in $U$ and let $F$ be the coordinates fixed to~$1$. Then $F$ itself lies in that neighborhood, so $X\in[F]^+\subseteq U$.

\begin{definition}\label{def:pos-formula}
A \emph{positive formula} over $D$ is a countable well-founded tree of nonempty finite or countably infinite disjunctions and conjunctions. Its leaves are $\bot$ or tests $[F]^+$, with $F$ finite. We write $\top=[\varnothing]^+$ and $\varphi(X)$ for truth at $X$. The \emph{conjunction depth} of a leaf is zero, and at internal nodes we set
\begin{equation}\label{eq:depth}
  \npos\Big(\bigvee_i\varphi_i\Big)=\sup_i\npos(\varphi_i)\,,
  \qquad
  \npos\Big(\bigwedge_i\varphi_i\Big)=\Big(\sup_i\npos(\varphi_i)\Big)+1\,.
\end{equation}
\end{definition}

The successor in~\eqref{eq:depth} comes after the supremum. Thus a conjunction of formulas of unbounded finite depths has depth $\omega+1$, while their disjunction has depth~$\omega$. Depth-zero formulas define precisely the upward closed open sets.

Every positive formula defines an upward closed Borel set. For such a definable set $U$, let $\ddd(U)$ be the least conjunction depth of a formula defining it. For a hereditary Borel family $\B\subseteq 2^D$ put
\begin{equation*}
  \rho(\B)=\ddd(2^D\setminus\B)\,.
\end{equation*}
For a Borel relation with hereditary sections, the following form of Dyck separation bounds all their ranks by one countable ordinal. We include the tree argument to make the uniformity explicit. For positive separation and its effective form, see~\cite{dyck,greg}.

\begin{lemma}[Uniform Dyck separation]\label{lem:dyck}
Let $Z$ be a standard Borel space and $A,B\subseteq Z\times 2^D$ analytic. Suppose that for each $z\in Z$ there are no $X\in A_z$ and $Y\in B_z$ with $X\subseteq Y$. There is a countable ordinal $\gamma$ such that, for each $z$, a positive formula of depth at most $\gamma$ holds throughout $A_z$ and fails throughout $B_z$.

Consequently $\rho$ is defined for every hereditary Borel family, and $\sup_{z\in Z}\rho(H_z)<\omega_1$ whenever $H\subseteq Z\times 2^D$ is Borel with hereditary sections.
\end{lemma}

\begin{proof}
Identify $D$ with $\omega$ and realize $Z$ as a Borel subset of $\omega^\omega$. Represent $A$ and $B$ as the projections of the bodies of trees $P$ and $Q$ on $\omega\times 2\times\omega$, adding the roots if necessary. For nodes $p=(a,s,u)\in P$ and $q=(b,t,v)\in Q$ of the same length $n$, call the pair compatible if $a=b$ and $s(i)\le t(i)$ for every $i<n$. The tree of compatible pairs is well founded. An infinite branch would witness $X\subseteq Y$ for a pair in $A_z\times B_z$ with the same parameter~$z$.

We separate the projections of the branches through $p$ and $q$ by a formula $\Phi_{p,q}(z,X)$, allowing tests on $z$ at the leaves. If $a\ne b$, use the test $z\in[a]$, where $[a]$ is the cylinder of extensions of $a$. If $a=b$ and $s(i)>t(i)$, use $[\{i\}]^+$. At a compatible pair put
\begin{equation*}
  \Phi_{p,q}=\bigvee_{p'\in\operatorname{succ}_P(p)}
                    \ \bigwedge_{q'\in\operatorname{succ}_Q(q)}\Phi_{p',q'}\,,
\end{equation*}
with empty disjunction and conjunction interpreted as $\bot$ and $\top$. A branch through $p$ selects a successor $p'$ for which every conjunct holds. A branch through $q$ selects a successor $q'$ that defeats every disjunct. This proves separation by induction.

Fixing $z$ replaces each parameter test in the root formula by a constant. Its original syntax tree bounds the depths for all $z$. Apply this construction to $A=(Z\times 2^D)\setminus H$ and $B=H$ for the last assertion, taking $Z$ to be a singleton for an individual family.
\end{proof}

\begin{lemma}[Monotonicity]\label{lem:mono}
If $\I\subseteq 2^D$ and $\J\subseteq 2^E$ are hereditary Borel families and $\I\mle\J$, then $\rho(\I)\le\rho(\J)$.
\end{lemma}

\begin{proof}
Let $q$ witness the reduction. In a formula of least depth for $\J^+$ replace each test $[F]^+$ by a depth-zero formula for its preimage under $q$. Such a formula exists because the preimage is open and upward closed. The resulting formula defines $\I^+$, and~\eqref{eq:depth} preserves its depth.
\end{proof}

We will also use this substitution for maps $q$ for which only the preimages of positive clopen tests are known to be upward closed and open. This suffices to bound the depth of the pullback of any positive formula.

\subsection{Farah ideals}

Every Borel ideal has rank at least one, since a nonempty upward closed open set contains a finite set. An ideal $\I$ on $\omega$ is \emph{Farah} if there are hereditary closed families $C_n\subseteq 2^\omega$ such that
\begin{equation*}
  X\in\I \quad\Longleftrightarrow\quad
  \forall n<\omega\ \exists k<\omega\quad X\setminus[0,k)\in C_n\,.
\end{equation*}
It is \emph{weakly Farah} if it is a countable intersection of hereditary $F_\sigma$ families. See~\cite{farah,he,kwela} for the history of these conditions.

\begin{prop}\label{prop:farah}
For a Borel ideal $\I$ on $\omega$, the following are equivalent.
\begin{enumerate}[label=(\roman*)]
  \item $\rho(\I)=1$.
  \item $\I$ is weakly Farah.
  \item $\I$ is Farah.
\end{enumerate}
\end{prop}

\begin{proof}
In a formula of depth at most one, each path meets at most one conjunction. Flattening disjunctions above these conjunctions expresses $\I^+$ as a countable union of countable intersections of upward closed open sets. Taking complements gives (ii).

Conversely, write $\I=\bigcap_n\bigcup_k K_{n,k}$ with $K_{n,k}$ compact and each union hereditary. Replacing $K_{n,k}$ by its downward closure leaves the union unchanged. This closure is compact, being the projection of the compact set of pairs $(X,Y)$ with $X\subseteq Y\in K_{n,k}$. The complements of the new pieces are upward closed and open, so the dual expression for $\I^+$ has depth one. The equivalence of (ii) and (iii) is due to Kwela~\cite[Theorem~2.3]{kwela}.
\end{proof}

\section{Ideals on labelled trees}\label{sec:tree}

Fix $0<\alpha<\omega_1$. We will construct an ideal $\I_\alpha$ whose rank is $\alpha+1$. Every infinite branch will be positive. To control the ordinary Borel complexity, we arrange that any infinite chain in a set with a suitable finite cover can be isolated in a single cone.

Order $T=\omega^{<\omega}$ by initial segment~$\pref$, with strict part~$\spr$. Write $s\cat i$ for the $i$th immediate successor of $s$. The cone $T_s$, cylinder $[s]$ and branch $B_x$ are given by
\begin{equation*}
  T_s=\{t\in T:s\pref t\}\,,\qquad
  [s]=\{x\in\omega^\omega:s\pref x\}\,,\qquad
  B_x=\{x\res n:n<\omega\}\,.
\end{equation*}
Choose $h:\omega\to\alpha$ taking each value infinitely often and label $s$ by $\ell(s)=h(|s|)$. Thus every node has extensions of every prescribed label below~$\alpha$.

\begin{definition}\label{def:I-alpha}
A node $s$ is a \emph{split} of $Y\subseteq T$ if $Y$ meets two distinct cones $T_{s\cat i}$ and $T_{s\cat j}$. We call $Y$ \emph{controlled} if $\ell(s)>\ell(t)$ whenever $s\spr t$ are splits of~$Y$. Let $\K_\alpha$ be the family of controlled sets and $\Hh_\alpha$ the family of sets covered by finitely many members of $\K_\alpha$. Put
\begin{equation}\label{eq:def-I-alpha}
  \I_\alpha=\{Y\in\Hh_\alpha:Y\text{ contains no infinite chain}\}\,.
\end{equation}
\end{definition}

A split need not belong to $Y$. For example, the first level of $T$ splits only at the root and belongs to $\I_\alpha$. A full branch has no splits and belongs to $\Hh_\alpha$, but is excluded by the chain condition. To see why finite covers enter the definition, take $n<m$ with $h(n)=h(m)$. The set $\{0^n\cat 1,0^m\cat 1\}$ has just one split. Its union with the singleton $\{0^{m+1}\}$ splits at both $0^n$ and $0^m$, violating control. Here $0^n$ is the string of $n$ zeros.

\begin{lemma}[Isolation of chains]\label{lem:isolation}
The family $\K_\alpha$ is compact and hereditary, and $\Hh_\alpha$ is hereditary and $F_\sigma$. For $Y\in\Hh_\alpha$, every branch contains only finitely many splits of $Y$. In particular,
\begin{equation}\label{eq:local}
  Y\in\I_\alpha
  \quad\Longleftrightarrow\quad
  Y\in\Hh_\alpha\ \text{ and no }Y\cap T_s\text{ is an infinite chain}\,.
\end{equation}
\end{lemma}

\begin{proof}
Passing to a subset can only remove splits. A violation of control is witnessed by two points for each of two splits, so $\K_\alpha$ is closed in $2^T$. By heredity, the sets covered by $k$ controlled sets form the image $\Hh_{\alpha,k}$ of $\K_\alpha^k$ under the continuous union map. These images are compact and their union over $k\ge1$ is $\Hh_\alpha$.

Write $Y=\bigcup_{j<k}Y_j$ with $Y_j\in\K_\alpha$. If infinitely many $x\res n$ split $Y$, choose at each such $n$ a point $w_n\in Y$ extending $x\res n$ and leaving $x$ at coordinate~$n$. Infinitely many of these points belong to the same $Y_j$. For any two of their indices $n<m$, the points $w_n,w_m$ witness a split of $Y_j$ at $x\res n$. The corresponding labels would form an infinite strictly decreasing sequence of ordinals.

Now let $C\subseteq Y$ be an infinite chain. Its union is a branch $x$, and $C$ contains arbitrarily long prefixes of~$x$. Choose $N$ beyond all splits of $Y$ on $x$. A node in $Y\cap T_{x\res N}$ leaving $x$ would, together with a longer member of $C$, witness another split. Thus $Y\cap T_{x\res N}$ is an infinite chain. This gives the nontrivial implication in~\eqref{eq:local}.
\end{proof}

\begin{prop}\label{prop:I-alpha-basic}
For $0<\alpha<\omega_1$, the family $\I_\alpha$ is a non-tall $\pithree$-complete ideal, and $\I_\alpha\res B_x=\Fin(B_x)$ for every $x\in\omega^\omega$.
\end{prop}

\begin{proof}
Singletons are controlled, and an infinite chain in a binary union has infinite intersection with one of the two sets. This proves finite union closure in~\eqref{eq:def-I-alpha}. Heredity follows from the definition. The trace on each branch consists of its finite subsets, giving both properness and failure of tallness.

For $s\in T$ put $G_s=\{Y:Y\cap T_s\text{ is an infinite chain}\}$. Being a chain is closed, and on chains infinitude is equivalent to meeting the open condition
\begin{equation*}
  \exists t\in Y\cap T_s\quad |t|\ge m
\end{equation*}
for every $m<\omega$. Thus $G_s$ is $G_\delta$, and~\eqref{eq:local} gives $\I_\alpha=\Hh_\alpha\cap\bigcap_s(2^T\setminus G_s)\in\pithree$.

For hardness, let $\Fin^\omega$ consist of the subsets of $\omega\times\omega$ with every row finite. The map $(i,j)\mapsto\langle i\rangle\cat 0^j$ embeds $\Fin^\omega$ as a trace of $\I_\alpha$. Only the root can split the image, and within each row all nodes are comparable.

To recall why $\Fin^\omega$ is complete, write a $\pithree$ set $P\subseteq 2^\omega$ as $\bigcap_i\bigcup_k C_{i,k}$ with each $C_{i,k}$ closed. Put
\begin{equation*}
  a_{i,n}(x)=\min\bigl(\{k\le n:[x\res n]\cap C_{i,k}\ne\varnothing\}\cup\{n+1\}\bigr)\,.
\end{equation*}
For fixed $i$ these integers are nondecreasing. They stabilize exactly when $x\in\bigcup_k C_{i,k}$, since $[x\res n]\cap C_{i,k}\ne\varnothing$ for arbitrarily large $n$ implies $x\in C_{i,k}$. The continuous map $x\mapsto\{(i,n):a_{i,n+1}(x)>a_{i,n}(x)\}$ therefore reduces $P$ to $\Fin^\omega$.
\end{proof}

\section{Exact ranks and positive Borel classes}\label{sec:exact}

\subsection{The branch test}

The lower bound rests on a feature of infinite branching. Full branches through distinct immediate successors of $s$ can converge in $2^T$ to the finite stem $L_s=\{t:t\pref s\}$. We can therefore allow any upward closed subset of $2^T$ that is topologically closed to serve as a leaf of depth zero. We call formulas with these additional leaves \emph{generalized positive formulas}. Write $D_s=L_s\cup T_s$.

\begin{lemma}[Branch test]\label{lem:branch}
Let $\varphi$ be a generalized positive formula of depth $d\le\alpha$. If $\{x\in[s]:\varphi(B_x)\}$ is comeager in $[s]$, then some controlled $W\subseteq D_s$ contains no infinite chain, satisfies $\varphi(W)$ and has $\ell(u)<d$ at every split~$u$.
\end{lemma}

\begin{proof}
We induct on the syntax tree, simultaneously for all $s$. A disjunct may have the same depth as its parent. The map $x\mapsto B_x$ is continuous, since the test $t\in B_x$ defines the cylinder $[t]$. Hence every subformula defines a Borel set of branches and has the Baire property there.

\emph{Leaves.} If the leaf $C$ is closed and upward closed, the set of branches satisfying it is closed and comeager in $[s]$, hence contains $[s]$. As $i$ tends to infinity, the sets $B_{s\cat i\cat 0^\omega}$ converge coordinatewise to $L_s$. Thus $L_s\in C$, and this finite chain has no splits.

\emph{Disjunctions.} If $\varphi=\bigvee_i\varphi_i$, some disjunct holds on a nonmeager set of branches in $[s]$. By the Baire property it holds on a comeager subset of a cylinder $[r]\subseteq[s]$. Its witness lies in $D_r\subseteq D_s$ and has all split labels below $\npos(\varphi_i)\le d$.

\emph{Conjunctions.} Write $\varphi=\bigwedge_{i\in M}\varphi_i$ with $\varnothing\ne M\subseteq\omega$. Set $d_i=\npos(\varphi_i)$ and $\beta=\sup_{i\in M}d_i$. Since $d=\beta+1\le\alpha$, we can choose $r$ extending $s$ with $\ell(r)=\beta$. Each $\varphi_i$ holds on a comeager set of branches in $[r\cat i]$. By induction there is a controlled witness
\begin{equation*}
  W_i\subseteq D_{r\cat i}=L_r\cup T_{r\cat i}
\end{equation*}
with no infinite chain and with all split labels below $d_i$.

Let $W=\bigcup_{i\in M}W_i$. By upward closure $W$ satisfies every conjunct. An infinite chain in $W$ would have an infinite tail in one cone $T_{r\cat i}$, hence in $W_i$. No proper prefix of $r$ splits $W$. Inside each successor cone the splits are exactly those of the corresponding $W_i$ and have labels below $\beta$. The only possible new split is $r$ itself, of label $\beta$. This proves control and the strict bound $\ell(u)<d$.
\end{proof}

\begin{cor}\label{cor:lower-bound}
No generalized positive formula of depth at most $\alpha$ defines $\I_\alpha^+$. In particular, $\rho(\I_\alpha)\ge\alpha+1$.
\end{cor}

\begin{proof}
Every $B_x$ is positive. A formula of the indicated depth holding on all $B_x$ also holds on a member of $\I_\alpha$ by Lemma~\ref{lem:branch} at the root.
\end{proof}

\subsection{Predicates for long extensions}

We seek a positive test that holds on infinite chains and fails on every finite union of controlled sets without infinite chains. To pass from one controlled set to a finite union we require the test to distribute over binary unions.

For $\beta<\omega_1$ and $s\in T$, let $P_\beta(s,Y)$ be the conjunction of the following clauses, one for each $m<\omega$ in~\eqref{eq:baseP} and each $(\gamma,m)\in\beta\times\omega$ in~\eqref{eq:stepP}.
\begin{align}
  &\exists t\in T_s\quad (|t|\ge m\ \text{and}\ t\in Y)\,, \label{eq:baseP}\\
  &\exists t\in T_s\quad (|t|\ge m\ \text{and}\ P_\gamma(t,Y))\,. \label{eq:stepP}
\end{align}
Each existential quantifier is a disjunction indexed by nodes of length at least $m$. There is a single outer conjunction. Induction gives $\npos(P_\beta(s,\cdot))\le\beta+1$, since the depths of its conjuncts are bounded by $\sup_{\gamma<\beta}(\gamma+1)=\beta$. The test depends only on $Y\cap T_s$, is upward closed in $Y$, and implies $P_\gamma(s,Y)$ for $\gamma<\beta$.

\begin{lemma}\label{lem:test}
For every $\beta<\omega_1$ and $s\in T$ the following assertions hold.
\begin{enumerate}[label=(\alph*)]
  \item $P_\beta(s,Y\cup Z)$ holds exactly when $P_\beta(s,Y)$ or $P_\beta(s,Z)$ holds.
  \item If $Y\in\K_\alpha$ contains no infinite chain and $P_\beta(s,Y)$ holds, then $Y\cap T_s$ has a unique least split $r$ under $\pref$, and $\ell(r)\ge\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $\beta=0$ the assertion says that the union of two sets of bounded lengths has bounded lengths. Suppose $\beta>0$ and both sets fail the test. Each then fails a clause of~\eqref{eq:stepP}. Indeed, a failure of~\eqref{eq:baseP} at $m$ leaves every cone rooted at length at least $m$ above $s$ empty of points of that set, so~\eqref{eq:stepP} fails at $(0,m)$. Take the coordinatewise maximum $(\gamma,m)$ of the two failure indices. Increasing either coordinate only strengthens the clause. For every eligible $t$ both $P_\gamma(t,Y)$ and $P_\gamma(t,Z)$ fail. Induction at $\gamma<\beta$ shows that their union fails the same clause. The converse follows from upward closure.

(b) By~\eqref{eq:baseP}, $Y\cap T_s$ is infinite. It contains incomparable nodes, so it has a split. Choose one, $r$, of shortest length. Any split incomparable with $r$ would give a shorter split at their longest common prefix. The same argument shows that every node of $Y\cap T_s$ longer than $r$ extends $r$.

We prove the label bound by induction, the case $\beta=0$ being immediate. For each $\gamma<\beta$, use~\eqref{eq:stepP} with $m=|r|+1$ to obtain $t$ with $P_\gamma(t,Y)$. Since $Y$ meets $T_t$, we have $r\spr t$. Induction gives a split $w\in T_t$ with $\ell(w)\ge\gamma$. Control implies $\ell(r)>\ell(w)\ge\gamma$ for every $\gamma<\beta$, as required.
\end{proof}

\begin{theorem}\label{thm:sharp}
For every $0<\alpha<\omega_1$,
\begin{equation}\label{eq:sharp}
  \I_\alpha^+=\Hh_\alpha^+\cup\{Y:P_\alpha(\varnothing,Y)\}\,,
  \qquad \rho(\I_\alpha)=\alpha+1\,.
\end{equation}
\end{theorem}

\begin{proof}
If $C$ is an infinite chain and $C\cap T_s$ is infinite, then $P_\beta(s,C)$ holds for every countable $\beta$. Indeed, arbitrarily long $t\in C\cap T_s$ still have $C\cap T_t$ infinite, giving both clauses by induction. Hence any set containing an infinite chain passes the test at the root.

If $Y\in\I_\alpha$, write $Y$ as a finite union of controlled subsets of $Y$. None contains an infinite chain, and none has a split of label at least $\alpha$. Lemma~\ref{lem:test}(b) excludes $P_\alpha$ on each piece, and part~(a) excludes it on $Y$. This proves the decomposition.

By Lemma~\ref{lem:isolation}, $\Hh_\alpha^+$ is a countable intersection of the upward closed open sets $2^T\setminus\Hh_{\alpha,k}$. Its depth is at most one. The disjunction in~\eqref{eq:sharp} therefore has depth at most $\alpha+1$, and Corollary~\ref{cor:lower-bound} gives equality.
\end{proof}

\subsection{Even and odd levels}

We use the positive Borel hierarchy on $2^D$ associated with monotone reducibility~\cite{cenzer,dougherty,dougherty2}. At level one, $\PS{1}$ consists of the open upward closed sets and $\PP{1}$ of the upward closed sets that are topologically closed. For $1<\xi<\omega_1$, define
\begin{align*}
  \PS{\xi}&=\Bigl\{\bigcup_{n<\omega}A_n:
                 A_n\in\bigcup_{1\le\eta<\xi}\PP{\eta}\text{ for each }n\Bigr\}\,,\\
  \PP{\xi}&=\Bigl\{\bigcap_{n<\omega}A_n:
                 A_n\in\bigcup_{1\le\eta<\xi}\PS{\eta}\text{ for each }n\Bigr\}\,.
\end{align*}
Each member of $\PS{1}$ is a union of positive clopen cones. Dually, each member of $\PP{1}$ is an intersection of upward closed clopen sets, as one sees by interchanging zeros and ones in its complement. Induction and finite distributivity now give
$\PS{\eta}\cup\PP{\eta}\subseteq\PS{\xi}\cap\PP{\xi}$ for $1\le\eta<\xi$, and closure of each class under finite unions and intersections. Continuous monotone preimages preserve all these classes.

Put $\delta_0=2$, $\delta_{\beta+1}=\delta_\beta+2$ and $\delta_\lambda=\sup_{\beta<\lambda}\delta_\beta$ for nonzero limits. Thus $\delta_\beta=2\cdot(1+\beta)$ in ordinal arithmetic. In particular $\delta_1=4$ and $\delta_\omega=\omega$.

\begin{theorem}\label{thm:positive-level}
For $0<\alpha<\omega_1$, the $\sigmathree$ set $\I_\alpha^+$ belongs to $\PP{\delta_\alpha}\setminus\PS{\delta_\alpha}$.
\end{theorem}

\begin{proof}
First, $P_\beta(s,\cdot)$ defines a $\PP{\delta_\beta}$ set. The clauses in~\eqref{eq:baseP} are open and upward closed, which proves the assertion for $\beta=0$. By induction, a clause in~\eqref{eq:stepP} belongs to $\PS{\delta_\gamma+1}$, where $\delta_\gamma+1<\delta_{\gamma+1}\le\delta_\beta$. Taking their intersection proves the assertion. Since $\Hh_\alpha^+\in\PP{2}$, the upper bound follows from~\eqref{eq:sharp}.

For the lower bound we show that every $\PS{\delta_\beta}$ set has a generalized formula of depth at most $\beta$. At $\beta=0$ such a set is a countable union of leaves in $\PP{1}$. At a successor step, a $\PS{\delta_\beta+2}$ set is a countable union of countable intersections of $\PS{\delta_\beta}$ sets. This adds one conjunction. At a nonzero limit $\lambda$, write the set as $\bigcup_n A_n$ with $A_n\in\PP{\eta_n}$ and $\eta_n<\delta_\lambda$. Choose $\beta_n<\lambda$ with $\eta_n<\delta_{\beta_n}$. Then $A_n\in\PS{\delta_{\beta_n}}$, so the disjunction has depth at most $\sup_n\beta_n\le\lambda$. Corollary~\ref{cor:lower-bound} now excludes $\I_\alpha^+$ from $\PS{\delta_\alpha}$.
\end{proof}

The adjacent level arises by taking a product of ideals. For ideals $\J_n$ on disjoint copies of $D_n$, the \emph{coordinatewise product} $\prod_n\J_n$ on $\bigsqcup_n D_n$ consists of the sets $Y$ with $Y_n=Y\cap D_n\in\J_n$ for every~$n$.

\begin{cor}\label{cor:odd-levels}
For $0<\alpha<\omega_1$, the ideal $\J=\I_\alpha^\omega$ is $\pithree$-complete and $\J^+\in\PS{\delta_\alpha+1}\setminus\PP{\delta_\alpha+1}$.
\end{cor}

\begin{proof}
Each row carries a trace copy of $\I_\alpha$, and $\J$ is a countable intersection of continuous preimages of $\I_\alpha$. Its complement is the union of the row preimages of $\I_\alpha^+$, giving the asserted upper bound.

Suppose $\J^+=\bigcap_n U_n$ with $U_n\in\PS{\delta_\alpha}$. Let $\iota_n$ insert a set into row $n$, leaving the other rows empty. Then $\iota_n^{-1}[U_n]$ belongs to $\PS{\delta_\alpha}$ and contains every branch $B_x$. By the generalized formula bound just proved and Lemma~\ref{lem:branch}, choose $Y_n\in\I_\alpha$ with $\iota_n(Y_n)\in U_n$. Now $Y=\bigcup_n\iota_n(Y_n)$ lies in $\J$, yet upward closure puts $Y$ in every $U_n$.
\end{proof}

\section{Tallness, indivisibility and the rank spectrum}\label{sec:spectrum}

\subsection{Products and finite blocks}

For any nonempty finite or countable family of Borel ideals,
\begin{equation}\label{eq:products}
  \rho\Bigl(\prod_n\J_n\Bigr)=\sup_n\rho(\J_n)\,.
\end{equation}
Each factor embeds as a trace, giving one inequality. For the other, take the disjunction of the formulas for the positive sets in the individual coordinates. Products preserve the class $\pithree$ and also tallness. Indeed, an infinite set either meets some coordinate in an infinite set or already has all sections finite.

One cannot embed a non-tall ideal as a positive trace of a tall ideal. We can, however, replace each point by a growing finite block and use a weak Rudin--Keisler reduction.

\begin{lemma}\label{lem:thick}
Every $\fsd$ ideal $\J$ has a tall $\fsd$ ideal $\widehat{\J}$ with $\J\wrk\widehat{\J}$ and $\rho(\widehat{\J})=\rho(\J)$. If $\J$ is $\pithree$-complete, so is $\widehat{\J}$.
\end{lemma}

\begin{proof}
Replace each point $s$ of the domain $D$ by a nonempty finite block $E_s$, taking disjoint blocks with only finitely many of size at most $m$ for each $m$. For $Y\subseteq\widehat D=\bigsqcup_s E_s$ and $m\ge1$ put
\begin{equation*}
  q_m(Y)=\{s:m|Y\cap E_s|\ge|E_s|\}\,,
  \qquad
  \widehat{\J}=\bigcap_{m\ge1}q_m^{-1}[\J]\,.
\end{equation*}
The maps $q_m$ are continuous and monotone. The family $\widehat{\J}$ is hereditary and $\fsd$, contains the finite sets and omits $\widehat D$. It is closed under binary unions because
\begin{equation*}
  q_m(Y\cup Z)\subseteq q_{2m}(Y)\cup q_{2m}(Z)\,.
\end{equation*}
From an infinite set choose one point in each occupied block. The resulting infinite set $Z$ has $q_m(Z)$ finite for each $m$ and hence belongs to $\widehat{\J}$.

Let $\pi$ collapse $E_s$ to $s$. Then $q_m(\pi^{-1}[X])=X$ for every $m\ge1$. This witnesses $\J\wrk\widehat{\J}$, transfers completeness and gives $\rho(\J)\le\rho(\widehat{\J})$. The reverse inequality follows by taking the disjunction of the pullbacks of a formula for $\J^+$ along the maps $q_m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Given a hereditary Borel family $\B$, choose a countable $\alpha\ge\max\{1,\rho(\B)\}$ by Lemma~\ref{lem:dyck}. Proposition~\ref{prop:I-alpha-basic}, Theorem~\ref{thm:sharp} and Lemma~\ref{lem:thick} give a non-tall and a tall $\pithree$-complete ideal with
\begin{equation*}
  \rho(\I_\alpha)=\rho(\widehat{\I_\alpha})=\alpha+1>\rho(\B)\,.
\end{equation*}
Lemma~\ref{lem:mono} rules out a continuous monotone reduction of either ideal to $\B$. The other assertions follow from~\eqref{eq:orders}.
\end{proof}

The same obstruction applies to a whole Borel family of potential upper bounds.

\begin{cor}\label{cor:no-unif}
Let $Z$ be standard Borel and $H\subseteq Z\times 2^\omega$ Borel with hereditary sections. The sections are not cofinal under $\mle$ for the tall $\pithree$-complete ideals or for the non-tall $\pithree$-complete ideals.
\end{cor}

\begin{proof}
In the preceding proof choose $\alpha$ above the common bound for $\rho(H_z)$ supplied by Lemma~\ref{lem:dyck}.
\end{proof}

\subsection{The support of an array}

For $Y\subseteq\omega\times\omega$ write $Y_i=\{j:(i,j)\in Y\}$ and $S(Y)=\{i:Y_i\ne\varnothing\}$. Each test $i\in S(Y)$ is open, but $S$ is discontinuous. Even the preimage of an $F_\sigma$ family can fail to be $\pithree$. To see this, index rows by $(i,k)\in\omega^2$ and let $\mathcal F$ consist of the sets containing $\{i\}\times\omega$ for some~$i$. Given $X\subseteq\omega^2$, put $j$ in row $(i,k)$ of $Y(X)$ exactly when $j\ge k$ and $(i,j)\in X$. Then $Y(X)$ depends continuously on $X$, and $S(Y(X))\in\mathcal F$ exactly when $X\notin\Fin^\omega$. The claim follows from $\pithree$-completeness of $\Fin^\omega$ and strictness of the Borel hierarchy~\cite{kechris}.

\begin{lemma}\label{lem:support}
For every $\fsd$ ideal $\J$ on $\omega$, the family $\{Y:S(Y)\in\J\}$ is $\fsd$.
\end{lemma}

\begin{proof}
For $p\in\omega^\omega$ let $b(Y,p)=\{i:\exists j<p(i)\ (j\in Y_i)\}$. This map is jointly continuous. We claim that
\begin{equation}\label{eq:comeager-support}
  S(Y)\in\J
  \quad\Longleftrightarrow\quad
  \{p:b(Y,p)\in\J\}\text{ is comeager in }\omega^\omega\,.
\end{equation}
The forward implication follows from heredity. Fix $Y$ and write $S=S(Y)$. The map $p\mapsto b(Y,p)$ is an open surjection onto $2^S$. In coordinate $i\in S$ the test is $p(i)>\min Y_i$, so a basic cylinder maps onto a cylinder and all unrestricted bits can be chosen independently.

If the right side of~\eqref{eq:comeager-support} holds, then $\J\res S$ is comeager in $2^S$. Otherwise its Borel complement would be comeager in some nonempty open set. The preimage would be comeager in the corresponding nonempty open set, since the map is continuous and open. This contradicts the hypothesis. Complementation in $S$ is a homeomorphism, so there is an $X\subseteq S$ with both $X$ and $S\setminus X$ in $\J$. Their union gives $S\in\J$.

Write $\{(Y,p):b(Y,p)\in\J\}=\bigcap_n\bigcup_k C_{n,k}$ with $C_{n,k}$ closed. By the Baire category theorem the section at $Y$ is comeager exactly when
\begin{equation*}
  \forall n<\omega\ \forall u\in\omega^{<\omega}\ \exists k<\omega\ \exists v\sqsupseteq u
  \quad \{Y\}\times[v]\subseteq C_{n,k}\,.
\end{equation*}
Indeed, for each $n$ the closed sections must have interiors with dense union, and this condition suffices. For fixed $n,k,v$ the inclusion is closed in $Y$, proving the required $\pithree$ bound.
\end{proof}

\subsection{Indivisible extensions}

For ideals $\J,\Lcl$ on $\omega$ define
\begin{equation}\label{eq:row-prod}
  R(\J,\Lcl)=\{Y\subseteq\omega^2:Y_i\in\J\text{ for all }i,\ S(Y)\in\Lcl\}\,.
\end{equation}
Rows and supports commute with unions, so this is an ideal. Every row carries $\J$ as a trace, since its support has at most one point. Every transversal $\{(i,f(i)):i<\omega\}$ carries $\Lcl$, since each row has at most one point. Thus every red-blue coloring gives either an entirely red row or a blue transversal. We use this observation twice.

\begin{theorem}\label{thm:ind}
Every $\fsd$ ideal $\J$ embeds as a trace of an indivisible $\fsd$ ideal $\J^*$ with $\rho(\J^*)=\rho(\J)$. The ideal $\J^*$ is tall exactly when $\J$ is tall.
\end{theorem}

\begin{proof}
Let $\J_0=\J$ and $\J_{n+1}=R(\J_n,\J_n)$, identifying each domain with $\omega$ when needed. By Lemma~\ref{lem:support} all these ideals are $\fsd$. A row gives $\J_n\tr\J_{n+1}$. For the reverse rank inequality use
\begin{equation*}
  \J_{n+1}^+=\bigcup_i\{Y:Y_i\in\J_n^+\}\ \cup\ \{Y:S(Y)\in\J_n^+\}\,.
\end{equation*}
The row maps are continuous and monotone. The support preimage of $[F]^+$ requires just that the finitely many rows in $F$ be nonempty, an upward closed open condition. The substitution following Lemma~\ref{lem:mono} therefore gives $\rho(\J_{n+1})=\rho(\J_n)$.

Tallness also passes from $\J_n$ to $\J_{n+1}$. From an infinite row take an infinite subset in $\J_n$. If all rows are finite, take an infinite subset of the support in $\J_n$ and select one point in each of those rows. In either case we obtain an infinite member of $\J_{n+1}$ inside the given infinite set.

Take $\J^*=\prod_{n<\omega}\J_n$ on the disjoint union of the domains $D_n$. The rank follows from~\eqref{eq:products}. The first coordinate carries $\J$, and the product is tall if $\J$ is tall. Conversely, tallness passes to every positive trace.

Color the union of the $D_n$ red and blue. In $D_{n+1}$ a row or a transversal supplies a monochromatic trace copy of $\J_n$. Choose $n_0<n_1<\cdots$ for which these copies have one color $c$. Since $j\le n_j$, successive row embeddings followed by the chosen copy give a trace embedding $e_j$ of $\J_j$ into color $c$ in $D_{n_j+1}$. The target blocks are distinct, so for $e=\bigsqcup_j e_j$,
\begin{equation*}
  X\in\J^*
  \ \Longleftrightarrow\ 
  \forall j\ \ e_j[X\cap D_j]\in\J_{n_j+1}
  \ \Longleftrightarrow\ 
  e[X]\in\J^*\,.
\end{equation*}
Lemma~\ref{lem:cb} gives an isomorphism with the restriction to the whole color class.
\end{proof}

\begin{theorem}\label{thm:spectrum}
Every nonzero countable ordinal $\xi$ is the rank of an indivisible $\pithree$-complete ideal, both tall and non-tall realizations being possible. In each case the ideals can be chosen to form a trace-increasing chain indexed by $0<\xi<\omega_1$, strictly increasing under $\mle$.
\end{theorem}

\begin{proof}
Put $\I_0=\Fin^\omega$. Its complement says that some row has entries arbitrarily far out, a depth-one condition. For $0<\xi<\omega_1$ set
\begin{equation*}
  K_\xi=\prod_{\alpha<\xi}\I_\alpha\,,
  \qquad
  \widetilde K_\xi=\prod_{\alpha<\xi}\widehat{\I_\alpha}\,.
\end{equation*}
Both products are $\pithree$-complete by their first factors, and their ranks are $\sup_{\alpha<\xi}(\alpha+1)=\xi$ by~\eqref{eq:products}. The first product has a non-tall trace, and the second is tall. Initial segments give trace embeddings within each chain.

A trace embedding $e$ of $\J$ into $\Lcl$ induces an embedding $e\times e$ of $R(\J,\J)$ into $R(\Lcl,\Lcl)$, since both the occupied rows and their contents are carried by $e$. Iteration and coordinatewise assembly yield $\J^*\tr\Lcl^*$. Thus $\mathcal M_\xi=K_\xi^*$ and $\widetilde{\mathcal M}_\xi=(\widetilde K_\xi)^*$ have the stated properties by Theorem~\ref{thm:ind}. Lemma~\ref{lem:mono} rules out every reverse reduction.
\end{proof}

\section{Codes and common upper bounds}\label{sec:codes}

A common $\fsd$ upper bound imposes a uniformity condition on the family of ideals below it. We first describe the codes involved, then construct an upper bound from an analytic set of codes. We identify countably infinite domains with $\omega$ by fixed bijections.

\subsection{Valid ideal codes}

Let $\mathsf{Tr}_2$ be the space of trees on $2$, including the empty tree. Closure under initial segments is a closed condition in $2^{2^{<\omega}}$. Hence $\Code=(\mathsf{Tr}_2)^{\omega\times\omega}$ is compact, metrizable and zero-dimensional. For $c=(T_{i,j})\in\Code$ put
\begin{equation*}
  E_c=\bigcap_{i<\omega}\bigcup_{j<\omega}[T_{i,j}]\,,
  \qquad
  \Id=\{c\in\Code:E_c\text{ is an ideal on }\omega\}\,,
\end{equation*}
where $[T]$ denotes the set of infinite branches through $T$. Every $\fsd$ family has such a code, and the evaluation relation $X\in E_c$ is jointly $\pithree$, since $X\in[T]$ is closed in $(T,X)$.

\begin{lemma}\label{lem:continuous-code}
If $Z$ is a zero-dimensional Polish space and $A\subseteq Z\times 2^\omega$ is $\pithree$, there is a continuous $c:Z\to\Code$ with $E_{c(z)}=A_z$ for every $z$.
\end{lemma}

\begin{proof}
Write $A$ as a countable intersection of countable unions of closed sets. It suffices to code the sections of one closed set $C$ continuously by trees. Write its complement as $\bigcup_m(U_m\times[v_m])$ with $U_m$ clopen and $v_m\in 2^{<\omega}$. Set
\begin{equation*}
  T_z=\{u\in 2^{<\omega}:\text{there is no }m<|u|
                 \text{ with }z\in U_m\text{ and }v_m\pref u\}\,.
\end{equation*}
This is a tree, and membership of a fixed node is a clopen condition on $z$. A pair outside $C$ is excluded at every length greater than both a witnessing index $m$ and $|v_m|$. All prefixes of a point of $C_z$ survive, so $[T_z]=C_z$.
\end{proof}

The local description~\eqref{eq:local} can be evaluated with labels in any linear order. When the order has an infinite descending sequence, the local test may overlook a branch. This gives a reduction in which only heredity can fail.

\begin{prop}\label{prop:valid}
The set $\Id$ is $\pone$-complete. Hardness already holds on a continuous family of codes whose sections all contain $\Fin$, omit the whole ground set and are closed under finite unions.
\end{prop}

\begin{proof}
Properness and membership of all finite sets are Borel tests on $c$. A failure of heredity or binary union closure is witnessed by a pair of reals satisfying a Borel condition. Thus $\Id$ is coanalytic.

Let $\LO$ be the compact space of strict linear orders on $\omega$ and $\WO$ its $\pone$-complete set of well-orders~\cite{kechris}. Fix $d:\omega\to\omega$ taking each value infinitely often. On $T=\omega^{<\omega}$ label $s$ by $d(|s|)$ and compare labels in $L\in\LO$. Define $\K_L$ and $\Hh_L$ as in Definition~\ref{def:I-alpha}, and set
\begin{equation*}
  \A_L=\{Y\in\Hh_L:\text{no }Y\cap T_s\text{ is an infinite chain}\}\,.
\end{equation*}
Control is closed jointly in $L,Y$, since a violation requires finitely many points and one comparison. The continuous union map on $k$ controlled pieces, retaining the common parameter $L$, has compact image. Thus membership in $\Hh_L$ is jointly $F_\sigma$, and membership in $\A_L$ is jointly $\pithree$.

For every $L$, the family $\A_L$ contains all finite sets. If $(Y\cup Z)\cap T_s$ is an infinite chain, then one of $Y\cap T_s$ and $Z\cap T_s$ is an infinite chain. Hence $\A_L$ is closed under binary unions. To see that $T\notin\Hh_L$, suppose finitely many controlled pieces cover $T$. For infinitely many $n$ with $d(n)=0$, the nodes $0^n\cat 1$ lie in one fixed piece. Three such indices $n_0<n_1<n_2$ give comparable splits $0^{n_0}$ and $0^{n_1}$ with equal labels, a contradiction.

For $L\in\WO$, transport the labels to the order type of $L$. Lemma~\ref{lem:isolation} identifies $\A_L$ with an ideal of the form~\eqref{eq:def-I-alpha}. Otherwise take $a_0>_L a_1>_L\cdots$ and $n_0<n_1<\cdots$ with $d(n_i)=a_i$. The set
\begin{equation*}
  Y=B_{0^\omega}\cup\{0^{n_i}\cat 1:i<\omega\}
\end{equation*}
splits exactly at the nodes $0^{n_i}$ and is controlled. Every cone based on the branch contains incomparable points of $Y$, and every other cone contains at most one point of $Y$. Thus $Y\in\A_L$, although $B_{0^\omega}\notin\A_L$ by the test at the root. Lemma~\ref{lem:continuous-code} now gives a continuous reduction of $\WO$ to $\Id$.
\end{proof}

\subsection{Amalgamation along branches}

Distinct branches meet in only finitely many nodes. This lets us prescribe the trace on each branch separately. To keep the resulting ideal in $\pithree$, we impose a finite bound on the sizes of antichains in each of its members.

\begin{lemma}[Branch amalgamation]\label{lem:uniform-bound}
Let $A\subseteq\omega^\omega\times 2^\omega$ be $\pithree$ with each $A_x$ an ideal. There is an $\fsd$ ideal $W$ on $T=\omega^{<\omega}$ such that $e_x(n)=x\res n$ identifies $A_x$ with $W\res B_x$ for every $x$.
\end{lemma}

\begin{proof}
A set has \emph{finite width} if the sizes of its antichains are bounded by a natural number. For $Y\subseteq T$ put $L_x(Y)=\{n:x\res n\in Y\}$ and define
\begin{equation}\label{eq:def-W}
  W=\{Y:Y\text{ has finite width and }L_x(Y)\in A_x
                                   \text{ for all }x\in\omega^\omega\}\,.
\end{equation}
Width is subadditive under unions and $L_x$ commutes with unions. Both conditions are hereditary and hold for finite sets. For $Y=e_x[X]$, the width is at most one, $L_x(Y)=X$, and every other $L_z(Y)$ is finite. This proves the trace assertion and properness.

Width at most $k$ is closed, since an antichain of size $k+1$ is a finite witness. The family of finite-width sets is therefore $F_\sigma$. A set of width at most $k$ is a union of $k$ chains. Indeed, Dilworth's theorem~\cite{dilworth} gives a coloring of each finite subset by $k$ colors with comparable nodes in each color class. Compactness of the space of colorings gives such a coloring of the whole set.

On $G_s=\{Y:Y\cap T_s\text{ is an infinite chain}\}$ let $x_s(Y)$ be the unique branch containing this chain, and put $L'_s(Y)=\{|t|:t\in Y\cap T_s\}$. Both maps are continuous on $G_s$. For a given $m$, a member $u\in Y\cap T_s$ longer than $m$ fixes the first $m+1$ entries of the branch on the neighborhood where $u$ remains present. The test for $m\in L'_s(Y)$ then reduces to $u\res m\in Y\cap T_s$.

For $Y$ of finite width we claim
\begin{equation}\label{eq:cone-tests}
  \begin{aligned}
    &L_x(Y)\in A_x\quad\text{for every }x\in\omega^\omega\\
    &\qquad\Longleftrightarrow\quad
    (x_s(Y),L'_s(Y))\in A\quad\text{for every }s\text{ with }Y\in G_s\,.
  \end{aligned}
\end{equation}
The forward implication follows from heredity. Conversely, fix $x$ such that $L_x(Y)$ is infinite and cover $Y$ by finitely many chains. In each chain not contained in $B_x$, choose a point off $B_x$. A sufficiently long prefix $s=x\res N$ is incomparable with all chosen points. None of their chains can meet $T_s$. Hence $Y\cap T_s$ is an infinite chain on $B_x$ and $L'_s(Y)=L_x(Y)\setminus[0,N)$. The cone test gives this tail in $A_x$, and adding finitely many levels gives $L_x(Y)\in A_x$. Finite level sets already belong to $A_x$.

For each $s$ the successful test is relatively $\pithree$ on $G_s$, hence equals $G_s\cap P_s$ there for some ambient $\pithree$ set $P_s$. The implication in~\eqref{eq:cone-tests} for this $s$ defines $(2^T\setminus G_s)\cup P_s$, which is $\pithree$ since $G_s$ is $G_\delta$. Intersect over $s$ and impose finite width to obtain the same bound for $W$.
\end{proof}

\begin{theorem}[Common upper bounds]\label{thm:bounded}
For a family $\mathcal F$ of $\fsd$ ideals on $\omega$, the following are equivalent.
\begin{enumerate}[label=(\roman*)]
  \item $\mathcal F$ has a common $\fsd$ upper bound under $\tr$.
  \item $\mathcal F$ has a common $\fsd$ upper bound under $\wrk$.
  \item Some analytic $C\subseteq\Id$ contains a code for every member of $\mathcal F$.
  \item $\mathcal F$ has a common indivisible $\fsd$ upper bound under $\tr$.
\end{enumerate}
\end{theorem}

\begin{proof}
By~\eqref{eq:orders}, (iv) implies (i) and (i) implies (ii). Suppose (ii) holds with upper bound $\J$. Code partial functions from $\omega$ to $\omega$ by $Z=(\omega\cup\{*\})^\omega$, using $*$ for an undefined value and the discrete topology on the alphabet. The map
\begin{equation*}
  q(f,X)=\{i:f(i)\ne *\text{ and } f(i)\in X\}
\end{equation*}
is jointly continuous. Thus $A_f=\{X:q(f,X)\in\J\}$ has a code $c(f)$ depending continuously on $f$ by Lemma~\ref{lem:continuous-code}. Every $A_f$ is hereditary and closed under binary unions. Validity therefore reduces to the Borel condition
\begin{equation*}
  f\in B\quad\Longleftrightarrow\quad
  q(f,\omega)\notin\J\ \text{ and }\ q(f,\{n\})\in\J\text{ for all }n\,.
\end{equation*}
The analytic set $c[B]\subseteq\Id$ contains a code for every member of $\mathcal F$, proving (iii).

For (iii) to (iv), the empty family has upper bound $\Fin$. Otherwise choose a continuous surjection $p:\omega^\omega\to C$~\cite{kechris}. The relation $X\in E_{p(x)}$ is jointly $\pithree$ and all its sections are ideals. Lemma~\ref{lem:uniform-bound} gives a common trace upper bound $W$, and Theorem~\ref{thm:ind} gives $W^*$.
\end{proof}

\begin{remark}
One code per ideal suffices in (iii). In fact, the set of all codes for $\Fin$ is not analytic. For $L\in\LO$, adjoin to $\Fin(\omega^2)$ all graphs of infinite strictly $L$-decreasing sequences. Being such a graph is jointly $G_\delta$, since each row must have exactly one point and violations of decrease are witnessed by two entries. The resulting families are jointly $\pithree$ and admit continuous codes by Lemma~\ref{lem:continuous-code}. They equal $\Fin(\omega^2)$ exactly on $\WO$.
\end{remark}

\subsection{Amalgamating tall ideals}

The ideal $W$ in~\eqref{eq:def-W} contains no infinite subset of an antichain. For tall sections we can repair this by adjoining every set of bounded chain height. The issue is to recover a $\pithree$ definition of the resulting sum.

\begin{prop}\label{prop:tall-bound}
A family $\mathcal F$ of tall $\fsd$ ideals has a common tall $\fsd$ trace upper bound exactly when some analytic set of valid codes for tall ideals contains a code for every member of $\mathcal F$. The upper bound can then be chosen indivisible.
\end{prop}

\begin{proof}
For a tall upper bound $\J$ repeat the argument for (ii) to (iii) in Theorem~\ref{thm:bounded}, using the Borel set
\begin{equation*}
  B_{\mathrm{bij}}=\{f\in B:\forall n\in\omega\ \exists!\,i\in\omega\quad f(i)=n\}\,.
\end{equation*}
Each $A_f$ is isomorphic to the trace of $\J$ on $\operatorname{dom}(f)$, which is positive by the definition of $B$. These traces are tall, and inverses of trace embeddings supply all required parameters.

Conversely, for the empty family take $(\widehat{\Fin})^*$. Otherwise parameterize the analytic set as above and take $W$ from Lemma~\ref{lem:uniform-bound}, with all $A_x$ tall. Let $H$ consist of all sets on which the sizes of chains are bounded. Chain heights are subadditive under unions. Put
\begin{equation*}
  W'=\{Y\cup Z:Y\in W,\ Z\in H\}\,.
\end{equation*}
Each $Z\in H$ meets each branch in a finite set, so $W'\res B_x=W\res B_x$ for every $x$. This proves properness and the trace assertion. Ramsey's theorem gives an infinite chain or an infinite antichain inside every infinite set. An antichain lies in $H$, and a chain lies on a branch whose trace is tall. Thus $W'$ is tall.

For $k<\omega$ prune $X$ by setting
\begin{equation*}
  D_k(X)=\{t\in X:\exists t_1,\ldots,t_k\in X\quad t\spr t_1\spr\cdots\spr t_k\}\,,
\end{equation*}
where $D_0(X)=X$. For each $t$, membership in $D_k(X)$ is open in $X$. Also $X\setminus D_k(X)$ has chain height at most $k$. We claim that $X\in W'$ exactly when both conditions below hold.
\begin{enumerate}[label=(\alph*)]
  \item Some $D_k(X)$ has finite width.
  \item For every $k$ and $s$, if $D_k(X)\cap T_s$ is an infinite chain on $B_x$, then its set of levels belongs to $A_x$.
\end{enumerate}
Indeed, if $X=Y\cup Z$ as above, take $k$ bounding the chain height of $Z$. Each $t\in D_k(X)$ has an extension in $Y$, possibly $t$ itself, since a witnessing chain of size $k+1$ cannot lie in $Z$. Incomparable nodes have incomparable extensions, so $D_k(X)$ has width at most that of $Y$. Condition (b) follows for every $k$ from $L_x(X)\in A_x$ and heredity. Conversely, at a $k$ as in (a), condition (b) gives $D_k(X)\in W$ by~\eqref{eq:cone-tests}. The discarded part belongs to $H$.

Condition (a) is $F_\sigma$, since an antichain of a given finite size in $D_k(X)$ is witnessed by an open condition. For (b) fix $k,s$. The domain
\begin{equation*}
  G_{k,s}=\{X:D_k(X)\cap T_s\text{ is an infinite chain}\}
\end{equation*}
is $G_\delta$. Incomparability has an open witness, and arbitrarily long nodes are required by countably many open conditions. On this domain the branch $x=x_{k,s}(X)$ depends continuously on $X$, since a long node in the pruned set fixes a long prefix of $x$. Moreover,
\begin{equation*}
  D_k(X)\cap T_s=X\cap B_x\cap T_s\,.
\end{equation*}
Every point on the right has arbitrarily many successive extensions on the infinite chain, proving the reverse inclusion. Thus the level set is $\{n\ge|s|:x\res n\in X\}$, continuous on $G_{k,s}$. As in Lemma~\ref{lem:uniform-bound}, the implication in (b) is $\pithree$ for each $k,s$. This proves $W'\in\pithree$, and Theorem~\ref{thm:ind} supplies the indivisible upper bound.
\end{proof}

\section{Cofinality and variation of rank}\label{sec:cofinal}

\subsection{A cofinal chain}

The code criterion gives a common upper bound for each Borel subset of $\Id$. A coanalytic rank supplies enough such subsets to exhaust $\Id$.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Proposition~\ref{prop:valid} and the coanalytic rank theorem~\cite{kechris} give Borel sets $C_\xi$ such that $\Id=\bigcup_{\xi<\omega_1}C_\xi$. For example, reduce $\Id$ continuously to the well-founded trees on $\omega$ and pull back the Borel sets of trees of rank below~$\xi$.

At stage $\xi<\omega_1$ let
\begin{equation*}
  \beta_\xi=\sup\bigl(\{1\}\cup\{\rho(\U_\eta):\eta<\xi\}\bigr)<\omega_1\,.
\end{equation*}
Enlarge $C_\xi$ by one code for $\I_{\beta_\xi}$ and one for each earlier $\U_\eta$. This adds only countably many codes. Theorem~\ref{thm:bounded} gives an indivisible $\fsd$ ideal $\U_\xi$ into which all ideals coded by the enlarged set embed as traces. For $\eta<\xi$ we have $\U_\eta\tr\U_\xi$ and
\begin{equation*}
  \rho(\U_\eta)\le\beta_\xi<\beta_\xi+1
  =\rho(\I_{\beta_\xi})\le\rho(\U_\xi)\,.
\end{equation*}
This rules out a reverse continuous monotone reduction. Every valid code occurs in some $C_\xi$, proving trace cofinality. By~\eqref{eq:orders} the chain is cofinal for all three reductions. A countable family has bounded rank and therefore cannot be cofinal even under $\mle$, by Theorem~\ref{thm:spectrum}.
\end{proof}

The chain $(\mathcal M_\xi)$ in Theorem~\ref{thm:spectrum} is not trace-cofinal. Indeed, every tall positive trace of each $\mathcal M_\xi$ has rank one. Each $\I_\alpha$ has this property. For $\alpha=0$ use monotonicity. For $\alpha>0$, a set $A$ carrying a tall trace cannot contain an infinite chain, since the trace on such a chain is $\Fin$. Thus $\I_\alpha\res A=\Hh_\alpha\res A$ is $F_\sigma$ and has rank one by Proposition~\ref{prop:farah}.

The property passes to countable products and to $R(\J,\Lcl)$. Indeed, on a set $A$ carrying a tall trace, every coordinate restriction in a product is either improper or a tall positive trace. For $R(\J,\Lcl)$ the same holds for the row restrictions $\J\res A_i$ and for $\Lcl\res S(A)$, the latter witnessed by choosing one point of $A$ in each occupied row. A full power set contributes the constant $\bot$ to the formula for positivity. The other terms have depth at most one, including the support term by the substitution in Theorem~\ref{thm:ind}. Taking their disjunction proves the property. Hence no $\mathcal M_\xi$ admits a trace copy of the tall rank-two ideal $\widetilde{\mathcal M}_2$.

\begin{cor}\label{cor:tall-cof}
Among tall $\fsd$ ideals the cofinalities under $\wrk$ and $\mle$ are both $\aleph_1$.
\end{cor}

\begin{proof}
For every $\fsd$ ideal $\I$ there is some $\xi$ with $\I\tr\U_\xi\wrk\widehat{\U_\xi}$. Each $\widehat{\U_\xi}$ is tall by Lemma~\ref{lem:thick}. The tall ideals in Theorem~\ref{thm:spectrum} rule out any countable cofinal family.
\end{proof}

\subsection{Trace cofinality for tall ideals}

A trace of a tall ideal on a positive set is tall. This restricts the codes one can combine in Proposition~\ref{prop:tall-bound}. Write
\begin{equation*}
  \Id_{\mathrm{tall}}=\{c\in\Id:E_c\text{ is tall}\}
\end{equation*}
and let $\kappa_{\mathrm{tr}}$ be the cofinality of the tall $\fsd$ ideals under $\tr$, with upper bounds required to be tall.

\begin{lemma}\label{lem:tall-codes}
The set $\Id_{\mathrm{tall}}$ is $\boldsymbol{\Pi}^1_2$-complete.
\end{lemma}

\begin{proof}
In addition to $c\in\Id$ we require that every infinite set contain an infinite member of $E_c$. This gives the $\boldsymbol{\Pi}^1_2$ upper bound.

For hardness we use a result of Greb\'ik and Hru\v{s}\'ak~\cite[proof of Proposition~3, arXiv version]{gh}. In the hyperspace of nonempty compact subsets $K$ of $2^\omega$, the following condition is $\boldsymbol{\Pi}^1_2$-complete.
\begin{equation*}
  \forall A\in[\omega]^\omega\ \exists Y\in K\quad |A\cap Y|=\infty\,.
\end{equation*}
Let $\mathcal D_K$ consist of subsets of finite unions of members of $K$ and finite sets. Membership in $\mathcal D_K$ is jointly $F_\sigma$ in $(K,X)$. For a fixed number of members of $K$ and a fixed finite error set, the covering condition is the projection of a closed relation with compact witness space. The displayed condition is equivalent to every infinite set containing an infinite member of $\mathcal D_K$, by the finite pigeonhole principle.

To ensure properness for every parameter, put $\mathcal S=\{X:\sum_{n\in X}1/(n+1)<\infty\}$ and use $\mathcal D_K\times\mathcal S$ on two disjoint copies of $\omega$. The ideal $\mathcal S$ is proper by divergence of the harmonic series, $F_\sigma$ by bounding partial sums, and tall by choosing a subsequence with summable weights. The product is always a proper ideal containing all finite sets, and it is tall exactly under the displayed condition. The hyperspace is zero-dimensional Polish, so Lemma~\ref{lem:continuous-code} gives the required continuous reduction.
\end{proof}

\begin{theorem}\label{q:tall-trace}
The cardinal $\kappa_{\mathrm{tr}}$ is the least number of Borel subsets of $\Code$ whose union is $\Id_{\mathrm{tall}}$. Relative to the consistency of $\mathsf{ZFC}$, the existence of a trace-cofinal $\omega_1$-chain of tall $\fsd$ ideals is independent of $\mathsf{ZFC}$.
\end{theorem}

\begin{proof}
Each Borel subset of $\Id_{\mathrm{tall}}$ in the ambient code space gives a single tall upper bound by Proposition~\ref{prop:tall-bound}. Conversely, for a fixed tall $\fsd$ ideal $\U$ on $\omega$ let
\begin{equation*}
  D_{\U}=\{c\in\Id:\exists e\in\operatorname{Inj}(\omega,\omega)\;
          \forall X\subseteq\omega\ (X\in E_c\iff e[X]\in\U)\}\,.
\end{equation*}
The relation $i\in e[X]$ is Borel in $(e,X)$, as it asserts that $e(n)=i$ for some $n\in X$. Since $\Id$ is coanalytic, $D_{\U}$ is $\Sn{2}$. For $c\in D_{\U}$, properness of $E_c$ implies $e[\omega]\notin\U$. Hence $E_c$ is a tall positive trace and $D_{\U}\subseteq\Id_{\mathrm{tall}}$.

By Sierpi\'nski's theorem~\cite[Theorem~2F.3]{mos}, each $D_{\U}$ is a union of at most $\aleph_1$ Borel sets. A trace-cofinal family of size $\kappa_{\mathrm{tr}}$ covers $\Id_{\mathrm{tall}}$ by the corresponding sets $D_{\U}$. Since $\kappa_{\mathrm{tr}}\ge\aleph_1$ by Corollary~\ref{cor:tall-cof}, this gives a union of at most $\kappa_{\mathrm{tr}}$ Borel sets, proving the equality.

Under the continuum hypothesis there are at most $\aleph_1$ codes, so $\kappa_{\mathrm{tr}}=\aleph_1$. Whenever this equality holds, enumerate a cofinal family as $(\J_\xi)_{\xi<\omega_1}$. At stage $\xi$, take the indivisible extension of the product of $\J_\xi$, all previously constructed ideals and a tall ideal of rank strictly above all their ranks. Such a rank is available by countability of $\xi$ and Theorem~\ref{thm:spectrum}. This yields a strictly increasing trace-cofinal chain of tall ideals by Theorem~\ref{thm:ind}.

In the other direction, Solovay's consistency theorem~\cite[Theorem~5B.5]{mos} gives a model of $\mathsf{ZFC}$ in which $2^{\aleph_0}=\aleph_{17}$ and some $\boldsymbol{\Pi}^1_2$ set is not a union of fewer than $\aleph_{17}$ Borel sets. We may take this set in $2^\omega$ by a Borel isomorphism. By Lemma~\ref{lem:tall-codes} it is a continuous preimage of $\Id_{\mathrm{tall}}$. Pulling back any Borel cover with union exactly $\Id_{\mathrm{tall}}$ gives the same lower bound for $\kappa_{\mathrm{tr}}$. The number of codes gives the reverse inequality, so $\kappa_{\mathrm{tr}}=2^{\aleph_0}=\aleph_{17}$ in this model.
\end{proof}

\subsection{Rank on continuous families}

Lemma~\ref{lem:dyck} bounds the ranks in any Borel family of valid codes. Even within a continuously parameterized family, determining which sections have rank one can be as hard as recognizing a well-founded tree.

\begin{prop}\label{prop:switch}
For each $1<\xi<\omega_1$ there is a continuous map $P\mapsto c(P)$ from the space $\mathsf{Tr}_\omega$ of trees on $\omega$ into $\Id$ such that every $E_{c(P)}$ is tall and $\pithree$-complete, and
\begin{equation*}
  \rho(E_{c(P)})=
  \begin{cases}
    1 & \text{if }P\text{ is well founded},\\
    \xi & \text{if }P\text{ has an infinite branch}.
  \end{cases}
\end{equation*}
\end{prop}

\begin{proof}
Take an $\fsd$ ideal $\J$ of rank $\xi$ and use Lemma~\ref{lem:uniform-bound} with $A_x=\J$ for all $x$. For a finite-width set $Y$, the level projection $\pi(Y)=\{|t|:t\in Y\}$ is a finite union of sets $L_x(Y)$, since a finite chain cover can be extended to finitely many branches. Thus the ideal $W$ of~\eqref{eq:def-W} satisfies
\begin{equation*}
  W^+=\{Y:Y\text{ has infinite width}\}\cup\{Y:\pi(Y)\in\J^+\}\,.
\end{equation*}
Infinite width requires antichains of arbitrarily large finite size and has depth one. The preimage under $\pi$ of $[F]^+$ requires a point on each level in $F$, an upward closed open condition. Hence $\rho(W)\le\xi$ by substitution.

For a tree $P\subseteq T$ put $V_P=\{Y\in W:Y\setminus P\text{ is finite}\}$. This is an ideal. Fix an enumeration $(t_i)_{i<\omega}$ of $T$. Then
\begin{equation*}
  |Y\setminus P|<\infty
  \quad\Longleftrightarrow\quad
  \exists m<\omega\ \forall i\ge m\quad(t_i\in Y\ \Longrightarrow\ t_i\in P)\,.
\end{equation*}
Thus membership in $V_P$ is jointly $\pithree$. For fixed $P$ the extra condition contributes a disjunct of depth one to the formula for $V_P^+$, so $\rho(V_P)\le\xi$.

If $P$ is well founded, each chain meets it finitely, and so does every finite-width set. It follows that $V_P=\Fin(T)$. If $x\in[P]$, then $V_P\res B_x=W\res B_x\cong\J$, forcing $\rho(V_P)=\xi$.

Finally take $V_P\times\Fin^\omega$ and apply Lemma~\ref{lem:thick} using the same blocks for every $P$. The product ensures completeness, and the blocks ensure tallness. The rank is preserved by~\eqref{eq:products} and Lemma~\ref{lem:thick}. The joint relation remains $\pithree$ because the row maps and all the fixed block maps are continuous. Lemma~\ref{lem:continuous-code} now gives the required codes.
\end{proof}

\section{Universal ideals in projective classes}\label{sec:projective}

Beros constructed weak Rudin--Keisler complete ideals in $\Sn{n}$ for $n\ge1$ and in $\pone$~\cite[Theorems~1.3 and~1.4]{beros}. His construction assigns an infinite block to each node of the binary tree. For ideals containing all finite sets we can use a single point at each node. Two branches overlap in only finitely many points, so one branch can carry a prescribed ideal without changing the trace on another.

\subsection{Generation along branches}

Let $D=2^{<\omega}$ and, for $z\in 2^\omega$, put $e_z(m)=z\res m$ and $B_z=e_z[\omega]$. Fix $n\ge1$ and a universal $\Sn{n}$ set $U\subseteq 2^\omega\times 2^\omega$, so that every $\Sn{n}$ subset of $2^\omega$ is a section $U_z$~\cite[Theorem~37.7]{kechris}. Form the family $\U$ generated by the finite sets and all $e_z[X]$ with $(z,X)\in U$. Thus $Y\in\U$ if there are a finite $F\subseteq D$ and finitely many $(z_j,X_j)\in U$, $j<k$, such that
\begin{equation}\label{eq:generated}
  Y\subseteq F\cup\bigcup_{j<k}e_{z_j}[X_j]\,.
\end{equation}
This relation of inclusion is closed for fixed $F,k$. A violation is witnessed by a single node, and membership of a node $s$ in $e_z[X]$ is the clopen test $z\res|s|=s$ and $|s|\in X$. Closure of $\Sn{n}$ under finite intersections, real projections and countable unions gives $\U\in\Sn{n}$. The family is hereditary, contains $\Fin(D)$ and is closed under finite unions.

\begin{lemma}\label{lem:analytic-trace}
Whenever $U_z$ is an ideal, $e_z$ identifies $U_z$ with $\U\res B_z$. In particular $\U$ is a proper restriction-universal $\Sn{n}$ ideal.
\end{lemma}

\begin{proof}
If $X\in U_z$, the set $e_z[X]$ is a generator. Conversely, apply~\eqref{eq:generated} to $Y=e_z[X]$. Intersect the cover with $B_z$ and pull it back by $e_z$. The finite set and all branches $B_{z_j}$ with $z_j\ne z$ contribute only a finite set $F'$. Hence
\begin{equation*}
  X\subseteq F'\cup\bigcup_{\substack{j<k\\z_j=z}}X_j\,.
\end{equation*}
All terms on the right belong to $U_z$, so $X\in U_z$. A section equal to $\Fin$ gives a branch outside $\U$, and every $\Sn{n}$ ideal occurs as a section.
\end{proof}

The generating family can include arbitrary sections of $U$. Only the section on the branch whose trace we compute must satisfy the ideal axioms.

\subsection{Coanalytic ideals}

For the coanalytic case we impose a condition on every branch. This requires a parameterization with hereditary, union-closed sections. By Beros's parameterization lemma~\cite[Lemma~3.1]{beros}, there is a coanalytic $A\subseteq 2^\omega\times 2^\omega$ with these properties whose sections include every coanalytic ideal. The sections in that lemma may be improper or omit singletons. Put
\begin{equation*}
  C_z=\Fin(\omega)\cup\{X:\exists k<\omega\quad X\setminus[0,k)\in A_z\}\,.
\end{equation*}
The relation $X\in C_z$ is coanalytic by closure under continuous preimages and countable unions. Each $C_z$ is hereditary and closed under finite unions, as one may take the larger of two cutoffs. Whenever $A_z$ contains all finite sets, adjoining a finite initial segment preserves membership, so $C_z=A_z$.

Define $\U_{\pone}$ on $2^{<\omega}$ by
\begin{equation}\label{eq:coanalytic-univ}
  Y\in\U_{\pone}
  \quad\Longleftrightarrow\quad
  \forall z\in 2^\omega\quad e_z^{-1}[Y]\in C_z\,.
\end{equation}
The map $(z,Y)\mapsto e_z^{-1}[Y]$ is continuous. Universal quantification over reals preserves coanalyticity, so $\U_{\pone}$ is coanalytic. The conditions on $C_z$ give heredity, finite union closure and membership of finite sets. For $Y=e_{z_0}[X]$ the test at $z_0$ says $X\in C_{z_0}$, and every other test concerns a finite set. Thus $e_{z_0}$ identifies $C_{z_0}$ with $\U_{\pone}\res B_{z_0}$, and $B_{z_0}$ is positive whenever $C_{z_0}$ is proper. Taking $C_{z_0}=\Fin$ proves properness of $\U_{\pone}$.

\subsection{Indivisibility and uniqueness}

The row and transversal alternatives in~\eqref{eq:row-prod} give a short criterion for a universal ideal to be indivisible.

\begin{lemma}\label{lem:universal-partition}
Suppose a class of ideals is closed under isomorphic relabellings and the operation $(\J,\Lcl)\mapsto R(\J,\Lcl)$. Every restriction-universal member of the class is indivisible.
\end{lemma}

\begin{proof}
Let $\U$ be universal. Embed $R(\U,\U)$ into $\U$ as a trace and pull a red-blue coloring of the ground set back to the array. An entirely red row gives a red trace copy of $\U$. If there is no such row, choose one blue point in each row. The resulting transversal gives a blue trace copy of $\U$. In either case Lemma~\ref{lem:cb} identifies the restriction to the entire color class with $\U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
For each indicated pointclass $\Gamma$, existence follows from Lemma~\ref{lem:analytic-trace} or~\eqref{eq:coanalytic-univ}. The row maps are continuous and the support map is Borel. Since $\Gamma$ is closed under Borel preimages and countable intersections, the operation $R$ preserves $\Gamma$. Lemma~\ref{lem:universal-partition} gives indivisibility. Two universal members embed into one another as traces, so Lemma~\ref{lem:cb} gives uniqueness up to isomorphism.
\end{proof}

\begin{cor}\label{cor:sone-complete}
For $\Gamma=\pone$ or $\Gamma=\Sn{n}$ with $n\ge1$, the restriction-universal ideal in $\Gamma$ is $\Gamma$-complete. In particular the universal analytic ideal is $\sone$-complete.
\end{cor}

\begin{proof}
Take a $\Gamma$-complete $C\subseteq 2^\omega$. For $\Gamma=\Sn{n}$ use the ideal generated by $\Fin(D)$ and the branches $B_z$ for $z\in C$. It belongs to $\Gamma$ by the argument for~\eqref{eq:generated}. For $\Gamma=\pone$ use the family of finite-width sets $Y$ such that every $z$ with $|Y\cap B_z|=\infty$ belongs to $C$. This condition is coanalytic, since failure is witnessed by a real $z\notin C$ with infinite intersection. Finite width is Borel, and the union of two sets can meet a branch infinitely only if one of them does.

Both families are proper ideals, since they contain all finite sets and omit any infinite antichain. In each case $B_z$ belongs to the ideal exactly when $z\in C$, by finite intersections of distinct branches. Compose the continuous map $z\mapsto B_z$ with the direct-image map of a trace embedding into the universal ideal.
\end{proof}

\section{Ideals that may omit singletons}\label{sec:conventions}

The axioms on the first page of~\cite[p.~65]{hm} require a proper hereditary family containing $\varnothing$ and closed under binary unions. They allow a singleton to be missing. The finite-valued submeasures on finite sets used in~\cite[Theorem~2.1]{hm} give ideals containing every singleton. We now answer the two parts of~\cite[Question~2.2]{hm} under the broader axioms.

\begin{prop}\label{prop:weak-convention}
If ideals may omit singletons, the following assertions hold.
\begin{enumerate}[label=(\alph*)]
  \item There is a restriction-universal analytic ideal. Every such ideal fails to be indivisible.
  \item The nonexistence conclusions of Theorem~\ref{thm:A} still hold.
\end{enumerate}
\end{prop}

\begin{proof}
(a) Let $\U$ on $D$ be the universal analytic ideal from Theorem~\ref{thm:C}. On adjoining a disjoint countably infinite set $F_\infty$, put
\begin{equation*}
  \widetilde{\U}=\{Y\subseteq D\sqcup F_\infty:Y\cap F_\infty=\varnothing
                                          \text{ and }Y\cap D\in\U\}\,.
\end{equation*}
This is an analytic ideal under the broader convention. Given such an ideal $\J$ on $E$, put $S=\{a\in E:\{a\}\in\J\}$. Heredity forces every member of $\J$ to be contained in $S$.

If $S\notin\J$, then $S$ is infinite and $\J\res S$ is a proper analytic ideal containing $\Fin(S)$. Choose a trace embedding $e_0:S\to D$ into $\U$. If $S\in\J$, then $\J=2^S$. In this case take any injection $e_0$ from $S$ into an infinite member of $\U$. Such a member exists because $\U$ contains a trace copy of $\Fin^\omega$, which contains infinite sets. In either case extend $e_0$ by an injection of $E\setminus S$ into $F_\infty$. The resulting map $e$ satisfies
\begin{equation*}
  e[X]\in\widetilde{\U}
  \quad\Longleftrightarrow\quad X\subseteq S\text{ and }e_0[X\cap S]\in\U
  \quad\Longleftrightarrow\quad X\in\J\,.
\end{equation*}

Now let $\mathcal V$ be any universal analytic ideal under these axioms. Its domain splits into the points whose singletons belong to $\mathcal V$ and those whose singletons do not. Both parts are infinite because $\mathcal V$ admits trace copies of $\Fin(\omega)$ and $\{\varnothing\}$ on $\omega$. Each restriction has only one kind of singleton, whereas $\mathcal V$ has both. Isomorphisms preserve singleton membership, so this partition witnesses failure of indivisibility.

(b) The witnesses in Theorem~\ref{thm:A} contain every finite set, and the only assumptions on the target are heredity and Borel definability.
\end{proof}

\section{A question about bounded rank}\label{sec:outlook}

Lemma~\ref{lem:mono} gives a necessary condition for a family to have a common $\fsd$ trace upper bound. The ranks of its members must be bounded below $\omega_1$.

\begin{question}\label{q:depth-slice}
For $0<\xi<\omega_1$, is there an $\fsd$ ideal into which every $\fsd$ ideal of rank at most $\xi$ embeds as a trace?
\end{question}

At $\xi=1$ this asks for a single $\fsd$ ideal containing trace copies of all Farah ideals. The upper bound itself may have larger rank. By Theorem~\ref{thm:bounded} it suffices to find an analytic subset of $\Id$ containing a code for each ideal in the given class. Selecting all codes of rank at most $\xi$ cannot achieve this. Apply Proposition~\ref{prop:switch} with $\xi+1$ in place of $\xi$. The inverse image of that set of codes is exactly the $\pone$-complete set of well-founded trees, so the set of codes is not analytic. The question allows both a choice of representatives and the inclusion of additional valid codes.

\printbibliography
\end{document}